\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1.03in]{geometry}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue!50!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xcolor}
\hypersetup{pdftitle={A four-state counterexample to Goel's Kron-gap conjecture and a strict local minimum for cover time},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newcommand{\one}{\mathbf{1}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\E}{\mathbb E}

\title{A four-state counterexample to Goel's Kron-gap conjecture and a strict local minimum for cover time}
\author{Christopher D. Long\thanks{Submitting contributor. The manuscript text is primarily AI-generated.}}
\date{9 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Goel conjectured that the degree-weighted sum of changes in the minimum cover-occupation energy under single-vertex elimination is at least one. We give a connected four-vertex graph with integer conductances for which this sum is exactly $424002102043563/424599842904565<1$. We also compute the Hessian of the minimum energy at the uniformly weighted complete graph. For each fixed order $n\ge3$ it is positive definite on the fixed-trace space of conductance perturbations. Consequently the loopless simple random walk on the complete graph strictly locally minimizes stationary expected cover time, up to common scaling, even when nonnegative holding masses are allowed. This settles the local perturbation case of Goel's Problem 9.2. The global Aldous--Fill cover-time conjecture remains open.
\end{abstract}

\section{Two questions about cover time}
Let $C$ be the first time a walk has visited every vertex, counting its starting vertex at time zero. Aldous and Fill ask whether every irreducible reversible discrete-time chain on $n$ states satisfies
\begin{equation}\label{eq:AF}
   \E_\pi C\ge(n-1)H_{n-1},\qquad H_j=\sum_{i=1}^j i^{-1},
\end{equation}
where $\pi$ is the stationary starting law \cite[Open Problem 6.30]{AF}. The loopless uniform complete graph has this mean by summing the geometric waiting times for successive discoveries. Shmalo proves the global inequality and characterizes equality for three and four states \cite[Theorem 1]{Shmalo}.

Goel proposed an inductive route to \eqref{eq:AF} using a single-vertex elimination inequality \cite[Theorem 1.4(4b) and Conjecture 9.1]{Goel}. Theorem~\ref{thm:counter} gives a counterexample to that inequality. Goel's Problem 9.2 also asks about complete graphs with arbitrary positive edge weights, beginning with perturbations of the uniformly weighted graph. Theorem~\ref{thm:local} treats that perturbation problem for every fixed $n$. Its neighborhood is in the full space of normalized edge weights, and its size may depend on $n$.

For a connected conductance graph, write $c_{ij}=c_{ji}\ge0$, $c_{ii}=0$, $d_i=\sum_jc_{ij}$, $L=\diag(d)-(c_{ij})$, and $T=\tr L$. For the symmetric continuous-time walk with generator $-L$, let
\[
 G(L)_{xi}=\E_x\int_0^C \one_{\{X_t=i\}}\,dt,
 \qquad \gamma(L)=\min_{p\in\Delta_n}p^\top G(L)p ,
\]
where $\Delta_n$ is the probability simplex. For a nonempty proper vertex set $A$, let $Z_A$ be the principal inverse $L_A^{-1}$ extended by zeros, and let $s_A=(-1)^{n-|A|+1}$. Then
\begin{equation}\label{eq:G}
 G(L)=\sum_A s_A Z_A,\qquad
 \gamma(L)=\frac1{\one^\top G(L)^{-1}\one},\qquad
 \mu=\gamma(L)G(L)^{-1}\one .
\end{equation}
Indeed, the expected occupation before exiting $A$ is $Z_A$. On a path stopped at a fixed time the sum of $s_A$ over proper sets containing its range is one if some vertex is unvisited and zero otherwise. Integration proves the first identity. Goel proves that $G$ is positive definite and that the mass-one minimizer $\mu$ is a probability vector \cite[Lemma 2.1]{Goel}. Shmalo uses the corresponding principal-inverse expansion for stationary cover time \cite[\S2]{Shmalo}.

With holding masses $\ell_i\ge0$, write $m_i=d_i+\ell_i$ and $M=\sum_i m_i$. The discrete chain has $P_{ij}=c_{ij}/m_i$ for $i\ne j$, $P_{ii}=\ell_i/m_i$, and $\pi_i=m_i/M$. Each visit before cover at $i$ has expected duration $1/d_i$ in continuous time and $m_i/d_i$ steps in discrete time. Averaging over $\pi$ yields
\begin{equation}\label{eq:holding}
    \E_\pi C=m^\top G(L)m/M\ \ge\ M\gamma(L)\ \ge\ T\gamma(L).
\end{equation}

\section{An exact failure of the elimination inequality}
For $B=V\setminus\{v\}$, the Kron reduction is the Schur complement
$L^{(v)}=L_{BB}-L_{Bv}L_{vB}/d_v$. Goel's Conjecture 9.1 asserts that
\[
       K(L)=\sum_v d_v\bigl(\gamma(L)-\gamma(L^{(v)})\bigr)\ge1
\]
for every connected edge-weighted graph on at least three vertices.

\begin{theorem}\label{thm:counter}
The four-vertex graph whose edge weights, in lexicographic order, are $(0,1,3,100,6,1)$ satisfies
\[
    K(L)=\frac{424002102043563}{424599842904565}
       =1-\frac{597740861002}{424599842904565}<1 .
\]
\end{theorem}
\begin{proof}
The degree vector is $(4,106,102,10)$. For a reproducible calculation of $\gamma(L)$, take the positive integer vector
\[
 v=(3638105105617,\ 819670404124,\ 2364432616809,\ 1286000203900)^\top.
\]
Its entries sum to $8108208330450$. Multiplication in \eqref{eq:G} gives
\[
  \sum_A s_A Z_A v=\frac{2303600000040420}{1571}\one,\qquad
  \gamma(L)=\frac{76786666668014}{424599842904565}.
\]
The multiplication uses four one-by-one, six two-by-two, and four three-by-three principal inverses, with signs $+,-,+$. Thus $v/(\one^\top v)$ certifies the minimum.

For a triangle with edge weights $(a,b,c)$ in lexicographic order,
\eqref{eq:G} gives
$G^{-1}\one=(c(a+b),b(a+c),a(b+c))^\top/(a+b+c)$,
so $\gamma=(a+b+c)/(2(ab+bc+ca))$.
Eliminating vertex $v$ adds $c_{iv}c_{vj}/d_v$ to each surviving edge $ij$. The triangle formula gives the four values below, with surviving vertices in increasing order.
\begin{center}
\begin{tabular}{cclc}
\toprule
$v$ & $d_v$ & Reduced edge weights & $6284\,\gamma(L^{(v)})$\\
\midrule
1 & 4   & $(100,6,7/4)$ & 431\\
2 & 106 & $(1,3,353/53)$ & 1130\\
3 & 102 & $(50/51,307/102,356/51)$ & 1119\\
4 & 10  & $(9/5,13/10,503/5)$ & 1037\\
\bottomrule
\end{tabular}
\end{center}
Substitution gives the asserted fraction.
\end{proof}

The graph is connected. Even if all six conductances are required to be positive, continuity of the principal inverses and the Schur complements preserves the strict inequality after a sufficiently small positive change in $c_{12}$. For comparison, the loopless stationary mean of the displayed graph is $41515192769796467/606826063110652>68$, well above the four-state bound $11/2$ in \eqref{eq:AF}.

\section{The complete graph is a strict local minimum}
Set $d=n-1$, $u=\one/n$, $\Pi=I-\one\one^\top/n$, and $H=H_d$.
The uniform complete graph with each edge of weight $1/n$ has Laplacian $\Pi$ and trace $d$. A common rescaling of the conductances preserves $T\gamma(L)$. We use the fixed-trace slice $L=\Pi+E$, where $E=E^\top$, $E\one=0$, and $\tr E=0$. This slice contains an open neighborhood of $\Pi$ consisting entirely of positive edge weights. Write $S=\tr(E^2)$, $D=\sum_i E_{ii}^2$, and $H_j^{(2)}=\sum_{i=1}^j i^{-2}$.

\begin{theorem}\label{thm:local}
At each fixed $n\ge3$ the minimum energy has expansion
\begin{equation}\label{eq:hess}
  \gamma(\Pi+E)=H+\tfrac12(\alpha_n S+\beta_n D)
                +O_n(\|E\|_F^3).
\end{equation}
For $n=3$, $(\alpha_3,\beta_3)=(3/2,0)$. For $n\ge4$, put $m=n-2$, $h=H_m$, $h_2=H_m^{(2)}$ and $H_2=H_{n-1}^{(2)}$. Then
\begin{align}
 \alpha_n&=\frac{2((m+1)h-h^2-h_2)}{m(m-1)},\label{eq:alpha}\\
 \beta_n&=\frac{n\big[(n^2-3n+4)H^2+(n+1)(n-2)H_2-2n(n-1)H+2(n-1)\big]}
                  {(n-1)(n-2)^2(n-3)}.\label{eq:beta}
\end{align}
Here $\alpha_n>0$ and $\beta_n>0$ for $n\ge4$. Hence the uniform complete graph is a strict local minimum of $T\gamma(L)$ up to scaling. The loopless uniform complete graph also strictly locally minimizes $\E_\pi C$ up to scaling, allowing arbitrary nonnegative holding masses.
\end{theorem}

\subsection*{Second variation}
At $L=\Pi$ symmetry gives $\mu=u$ and $G\one=nH\one$ by the continuous-time coupon collector calculation. On $\one^\perp$, $G$ acts as $n/d$ times the identity. Indeed, Goel's identity $GL=I-Q$ uses the last-discovered-vertex kernel $Q$ \cite[Lemma 2.1]{Goel}. Here $Q$ has all off-diagonal entries $1/d$ and zero diagonal. All principal inverses in \eqref{eq:G} are analytic near $\Pi$, hence so is $\gamma$.

Primes now denote derivatives along $\Pi+\varepsilon E$ at $\varepsilon=0$. The first derivative of $\gamma$ vanishes because the permutation average of $E$ has zero diagonal, constant off-diagonal entries and zero row sums, so this average is zero. Differentiating $G\mu=\gamma\one$ gives $\mu'=-G^{-1}G'u$. Differentiating $\gamma'=\mu^\top G'\mu$ now gives
\begin{equation}\label{eq:env}
 \gamma''=u^\top G''u-2(G'u)^\top G^{-1}G'u .
\end{equation}
For $k=|A|$ and $q=n-k$, the inverse of $\Pi_A$ is $I_A+\one_A\one_A^\top/q$, so $(Z_Au)_A=\one_A/q$. The derivative of an inverse gives
\begin{equation}\label{eq:second}
  u^\top G''u=2\sum_A s_A\left[
  \frac{\|E_A\one_A\|^2}{q^2}+
  \frac{(\one_A^\top E_A\one_A)^2}{q^3}\right].
\end{equation}
For the other term,
\begin{equation}\label{eq:kappa}
  G'u=\kappa\,\diag(E),\qquad
  \kappa=\frac{n(H-1)}{(n-1)(n-2)},
\end{equation}
where $\diag(E)$ here denotes the column of diagonal entries. To check this formula, condition a uniform $k$-subset on containing $i$. The conditional means of $(E_A\one_A)_i$ and $\one_A^\top E_A\one_A$ are respectively
$qE_{ii}/(n-1)$ and $q(n-2k)E_{ii}/((n-1)(n-2))$. These follow by including each other index with probability $(k-1)/(n-1)$ and each ordered distinct pair with probability $(k-1)(k-2)/((n-1)(n-2))$, and using $E\one=0$, $\tr E=0$. In $G'u=-\sum_A s_A Z_A E Z_Au$ the resulting coefficient per signed binomial is
\[
  -\frac{k}{n}\left[\frac1{n-1}+\frac{n-2k}{(n-1)(n-2)q}\right].
\]
Summing gives \eqref{eq:kappa} by the first harmonic identity below. The correction subtracted in \eqref{eq:env} is thus $2d\kappa^2D/n$.

\subsection*{Evaluation of the quadratic form}
For $n\ge4$, write $b_j=\binom{k}{j}/\binom{n}{j}$ with numerator zero if $j>k$. The means in \eqref{eq:second}, over uniform $k$-subsets, are linear combinations of $S$ and $D$ with coefficients
\[
\begin{array}{c|cc}
& S & D\\ \hline
\E_A\|E_A\one_A\|^2 & b_2-b_3 & b_1-3b_2+2b_3\\
\E_A(\one_A^\top E_A\one_A)^2
 & 2b_2-4b_3+2b_4 & b_1-7b_2+12b_3-6b_4 .
\end{array}
\]
For example, in the second row group $E_{ij}E_{ab}$ by the number of distinct indices. One index gives $D$. Two give $2S-7D$, with contributions $-4D$ from triples, $-D$ from the two diagonal factors, and $2(S-D)$ from repeated off-diagonal factors. For three indices, an internal pair gives $4D$ in total, and a cross pair gives $4(2D-S)$. The four-index contribution is the negative of the other three combined since $\sum_{ij}E_{ij}=0$. The same grouping of $E_{ij}E_{ia}$ over one, two and three indices gives $D,S-3D,2D-S$.

For clarity, let $\mathcal B f=\sum_{q=1}^n(-1)^{q+1}\binom nq f(q)$. The four moments needed here are
\[
 \mathcal B(q)=0,\qquad \mathcal B(1)=1,\qquad
 \mathcal B(q^{-1})=H_n,\qquad
 \mathcal B(q^{-2})=(H_n^2+H_n^{(2)})/2 .
\]
The last two follow by comparing the constant and linear coefficients at $x=0$ in
$\sum_{q=0}^n(-1)^q\binom nq/(q+x)=n!/[x(x+1)\cdots(x+n)]$.
If $c_1,c_2$ denote either column of the displayed table, its contribution to \eqref{eq:second} is $\mathcal B[2c_1/q^2+2c_2/q^3]$, with $k=n-q$. The extra term $q=n$ vanishes. To make the simplification explicit, put $J=n(n-1)(n-2)(n-3)$. After multiplication by $J$, the coefficient functions in those two columns have the following numerators in the basis $q,1,q^{-1},q^{-2}$:
\[
\begin{array}{c|rr}
 & S & D\\ \hline
q      &2(n-1)&-4n\\
1      &-4n^2+6n-6&6n^2+6n\\
q^{-1} &2n^3-4n^2+10n-4&-2n^3-8n^2-2n\\
q^{-2} &-4n^2+4n&2n^3+2n^2
\end{array}
\]
Applying the four moments, dividing by $J$, and subtracting $2d\kappa^2/n$ in the $D$ column gives \eqref{eq:alpha} and \eqref{eq:beta}. For $n=3$ the triangle calculation gives $\gamma(L)=\tfrac34\tr(L^\dagger)$, where $L^\dagger$ is the inverse on $\one^\perp$ extended by zero. Indeed the two nonzero eigenvalues have sum $2(a+b+c)$ and product $3(ab+bc+ca)$. Expanding the inverse on $\one^\perp$ gives \eqref{eq:hess} with the stated coefficients.

\subsection*{Strict positivity and holding}
For $m\ge2$, $h_2<h$ and $h\le(m+1)/2$. Thus
\[
 \alpha_n-\frac{h}{m}
  =\frac{(m+3)h-2(h^2+h_2)}{m(m-1)}>0.
\]
For $4\le n\le10$, the bracketed numerator in \eqref{eq:beta} takes, in order, the positive values
\[
 \frac52,\quad \frac{199}{18},\quad\frac{2065}{72},\quad
 \frac{26071}{450},\quad\frac{20209}{200},\quad
 \frac{14110189}{88200},\quad\frac{83441369}{352800}.
\]
For $n\ge11$ one has $H\ge2$, $H_2\ge1$, and $H\le(n+1)/4$. The last bound follows from $H_{10}<3$ by induction. Using $H^2\ge 2H$ in \eqref{eq:beta} bounds the bracket below by
$-4(n-2)H+(n+1)(n-2)H_2+2(n-1)\ge2(n-1)>0$.

Since $S=\|E\|_F^2$, positive curvature and the uniform analytic remainder in \eqref{eq:hess} imply a strict minimum on the fixed-trace slice. At $\Pi$ the loopless stationary law is exactly the minimizing $u$, so equality holds in \eqref{eq:holding}. For a perturbed normalized Laplacian the lower bound $T\gamma$ already exceeds $dH$. On the uniform ray any positive total holding mass gives $M>T$ in \eqref{eq:holding}. This proves Theorem~\ref{thm:local}. The argument provides a neighborhood for each fixed $n$ and leaves the inequality for arbitrary positive edge weights in Problem 9.2 open.

\paragraph{Computational checks.}
The four-state certificate was also checked by solving first-step occupation equations with the visited set included in the state. Exact symbolic simplification verified both harmonic coefficients. The signs and the Taylor expansion above supply the proof for arbitrary order.

\end{document}